\documentclass[11pt]{amsart}

\usepackage[letterpaper,margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\IfFileExists{microtype.sty}{\usepackage{microtype}}{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}

\title{Separating Vertices by Counts of Avoiding Walks}
\author{Nikhil Acharya}
\address{Department of Mathematics and Computing, National Institute
of Technology Hamirpur, Hamirpur, Himachal Pradesh 177005, India}
\email{25bma025@nith.ac.in}

\begin{document}

\begin{abstract}
Walks between two vertices can reveal structural information about a graph and can be used to distinguish its vertices. Related work has focused on vertex distinguishability through walk counts, walk equivalence and spectral properties, but the role of endpoint selection in distinguishing vertices through walk-avoidance counts remains less understood.

In this paper, we study vertex separation using counts of fixed-length walks between a chosen endpoint pair that avoid specified vertices. We characterise exactly which endpoint pairs can separate a given pair of vertices, showing that this depends on the components remaining after vertex deletion. We further show that the only inseparable pair is the two interior vertices of the four-vertex path, that two endpoint pairs never suffice for graphs of order at least four, and that three pairwise disjoint endpoint pairs always suffice for connected graphs of order at least six.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

Let \(G=(V,E)\) be a finite, simple, connected graph. Choose distinct endpoints \(s,t\in V\), and let \(u,v\) be two other vertices. For a fixed length \(L\), we ask whether the walks from \(s\) to \(t\) can distinguish \(u\) from \(v\). Because a walk that avoids a vertex lies in the graph obtained by deleting it, the components left after vertex deletion will be central to the answer.

More precisely, we compare three counts: the walks that avoid \(u\), those that avoid \(v\), and those that avoid both. The endpoint pair distinguishes the vertices when these counts are not all equal. Equivalently, at least one walk visits exactly one of \(u\) and \(v\).

This viewpoint gives two related problems. First, for a given pair \(u,v\), which choices of endpoints can distinguish them, and what is the shortest walk length that does so? Second, how many endpoint pairs are needed to distinguish every pair that can be distinguished at all? We answer both by reducing the walk-count comparison to the component structure of the graph.

\section{Related work}
\label{sec:related}

Walk-count methods provide several ways to compare vertices. Counts of walks from a fixed starting vertex can also reveal information about the graph as a whole \cite{fuhlbruck2024}. Closed-walk counts underpin notions such as walk equivalence, in which vertices have the same closed-walk counts at every length, and cospectrality, in which deleting either vertex gives graphs with the same adjacency spectrum. Strong cospectrality further compares how vertices appear in the eigenvectors \cite{morfonios2021,godsil2024}. Other work uses subgraph centrality, a weighted combination of closed-walk counts, to distinguish vertices \cite{ballini2020}, or studies cospectral vertices arising from structural symmetries \cite{erden2026}. These approaches compare the walk or spectral signatures associated with vertices. Here, instead, we choose the endpoints and count walks that avoid the vertices being compared.

A second point of comparison is metric dimension. In that setting, selected vertices distinguish the graph's vertices by their distance vectors, and a resolving set is a collection of landmarks that gives each vertex a unique vector \cite{kuziak2021,tillquist2021}. Our measurements have a similar identifying purpose, but each measurement uses an endpoint pair and compares three walk-avoidance counts rather than distances from a landmark.

Vertex deletion also links our question to work on removal-cospectral sets, where deleting different vertex sets is compared through the resulting characteristic polynomials \cite{schwenk1979}. Walk-generating functions provide another algebraic framework for organizing counts across lengths \cite{tsuji2018}. More broadly, latent symmetries have been used to locate and identify graph targets, while also exposing cases in which vertices cannot be distinguished \cite{dukov2026}.

Related identification questions arise in network fault localisation. End-to-end path measurements can be used to locate faulty vertices \cite{ma2017}, and electrical measurements have been studied for identifying faulty edges in resistive networks \cite{fiedorowicz2025}. These models differ from ours in their measurement rules, but share the goal of identifying an unknown part of a network from a limited set of observations.

Together, these lines of work motivate vertex identification through walks, deletion, distances, and network measurements. They do not, however, characterize which chosen endpoint pairs separate two vertices under walk avoidance, or how many endpoint pairs are needed to cover all separable pairs. We address these questions by showing that the answer is encoded by the components remaining after vertex deletion.

\section{Problem setup}
\label{sec:sep}
We now state the counting rule precisely. Let \(n=|V|\), choose distinct endpoints \(s,t\), and write \(p=\{s,t\}\). For a set \(K\subseteq V\setminus p\), let \(N_K(p,L)\) be the number of length-\(L\) walks from \(s\) to \(t\) that avoid every vertex in \(K\). In particular, \(N_u(p,L)=N_{\{u\}}(p,L)\).

The endpoint pair \(p\) is admissible for \(\{u,v\}\) when neither endpoint is \(u\) or \(v\). We say that \(p\) separates \(u\) and \(v\) at length \(L\) if \(N_u(p,L)\), \(N_v(p,L)\), and \(N_{\{u,v\}}(p,L)\) are not all equal; it separates them if this happens for at least one length. A pair is separable if some admissible endpoint pair separates it. A family \(\mathcal{P}\) resolves \(G\) if it separates every separable pair.

The next step is to translate this definition into a condition on individual walks. Once that condition is clear, deleting either candidate vertex will determine exactly where separating endpoints can lie.

\section{Structural Results}

\begin{lemma}[Walk criterion for separation]
\label{lem:oneortheother}
Let $p=\{s,t\}$ be admissible for $\{u,v\}$, and fix a length $L$.
The endpoint pair $p$ separates $u$ from $v$ at length $L$ if and
only if there is an $s$--$t$ walk of length $L$ that enters exactly
one of the two vertices.
\end{lemma}

\begin{proof}
Consider the set of all $s$--$t$ walks of length $L$. The walks
avoiding both $u$ and $v$ form a subset of those avoiding $u$, and
also a subset of those avoiding $v$. If
\[
N_u(p,L)=N_v(p,L)=N_{\{u,v\}}(p,L),
\]
these nested finite sets must be equal. Hence, every walk avoiding
$u$ also avoids $v$, and every walk avoiding $v$ also avoids $u$.
No walk can therefore enter exactly one of the two vertices.

Conversely, suppose some walk enters exactly one of $u$ and $v$.
If it enters $u$ but avoids $v$, it is counted by $N_v(p,L)$ but
not by $N_{\{u,v\}}(p,L)$. The reverse holds for a walk entering
$v$ but avoiding $u$. In either case, the three counts cannot all
be equal.
\end{proof}

For a vertex $v$, write $G-v$ for the graph obtained by deleting
$v$ and all edges incident to it. Every walk counted by
$N_v(p,L)$ avoids $v$ at every step, so it is also a walk in
$G-v$. In particular, if such a walk visits $u$, its endpoints
and $u$ must all belong to the same connected component of $G-v$.

\begin{theorem}[Characterisation of separating endpoint pairs]
\label{thm:whichpairs}
Let $u\neq v$, let $A$ be the component containing $u$ in $G-v$,
and let $B$ be the component containing $v$ in $G-u$. An endpoint
pair $p=\{s,t\}$ admissible for $\{u,v\}$ separates $u$ from $v$
if and only if either both endpoints belong to
$A\setminus\{u\}$ or both belong to $B\setminus\{v\}$.
\end{theorem}

\begin{proof}
Suppose first that both endpoints $s$ and $t$ belong to
$A\setminus\{u\}$. Since $A$ is connected, there is a path from
$s$ to $u$ and another from $u$ to $t$, both lying entirely in
$A$. Concatenating these paths gives an $s$--$t$ walk that enters
$u$ and avoids $v$. Since $s\neq u$, the walk enters $u$ after
its first step. By Lemma~\ref{lem:oneortheother}, the endpoint
pair separates $u$ and $v$ at the length of this walk.
The same argument applies when both endpoints belong to
$B\setminus\{v\}$, with the roles of $u$ and $v$ exchanged.

Conversely, suppose that $p$ separates $u$ and $v$. By
Lemma~\ref{lem:oneortheother}, there is a walk of some length
that enters exactly one of these vertices. If the walk enters
$u$ but avoids $v$, it lies entirely in $G-v$. Since it visits
$u$, its endpoints $s,t$ and $u$ all belong to the component
$A$. As $p$ is admissible, neither endpoint is $u$, so both
belong to $A\setminus\{u\}$. A walk entering $v$ but avoiding
$u$ gives the corresponding conclusion for
$B\setminus\{v\}$.
\end{proof}

For vertices $x,y$ in a connected subgraph $H$, let
$d_H(x,y)$ denote the length of a shortest path between them
whose vertices all lie in $H$.

\begin{proposition}[Least separating length]
\label{prop:length}
Let $p=\{s,t\}$ be admissible for $\{u,v\}$ and suppose that
$p$ separates $u$ from $v$. Let $A$ be the component of $u$ in
$G-v$, and let $B$ be the component of $v$ in $G-u$. The least
length at which $p$ separates $u$ from $v$ is the smallest of
\[
d_A(s,u)+d_A(u,t), \qquad
d_B(s,v)+d_B(v,t),
\]
including the first expression only when both endpoints lie in
$A\setminus\{u\}$, and the second only when both lie in
$B\setminus\{v\}$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:oneortheother}, separation occurs at length
$L$ precisely when an $s$--$t$ walk of length $L$ enters one of
the two vertices and avoids the other.

Consider a walk that enters $u$ and avoids $v$. It lies in
$G-v$ and visits $u$, so its vertices all belong to the
component $A$. Splitting the walk at an occurrence of $u$ shows
that its length is at least
\[
d_A(s,u)+d_A(u,t).
\]
This length is attainable by concatenating a shortest path from
$s$ to $u$ in $A$ with a shortest path from $u$ to $t$ in $A$.
The resulting walk avoids $v$ and enters $u$, so it separates
the two vertices by Lemma~\ref{lem:oneortheother}.

The same argument for a walk entering $v$ and avoiding $u$
gives the least possible length
\[
d_B(s,v)+d_B(v,t).
\]
By Theorem~\ref{thm:whichpairs}, at least one of these two
possibilities is available. The least separating length is
therefore the smaller of the available values.
\end{proof}

\begin{corollary}
\label{cor:noncut}
If deleting $v$ leaves $G$ connected, every endpoint pair
admissible for $\{u,v\}$ separates $u$ from $v$. The same
conclusion holds if deleting $u$ leaves $G$ connected.
\end{corollary}

\begin{proof}
If $G-v$ is connected, then $A=V\setminus\{v\}$, and hence
\[
A\setminus\{u\}=V\setminus\{u,v\}.
\]
Every admissible endpoint pair has both endpoints in this set.
Theorem~\ref{thm:whichpairs} therefore guarantees separation.
The case in which $G-u$ is connected follows by exchanging
$u$ and $v$.
\end{proof}

A cut vertex is a vertex whose deletion disconnects the graph.
The corollary shows that if either of two vertices is not a cut
vertex, every admissible endpoint pair separates them. Thus,
a pair that cannot be distinguished by an endpoint pair must
consist of two cut vertices.

\begin{theorem}
\label{thm:resolve}
Let $G$ be a connected graph on $n\geq 4$ vertices, and let
$u\neq v$. There is an endpoint pair that separates $u$ and
$v$, unless $G$ is the path on four vertices and $u$ and $v$
are its two interior vertices. For this exceptional pair, no
endpoint pair separates the vertices at any length.
\end{theorem}

\begin{proof}
Let $A$ be the component of $u$ in $G-v$, and let $B$ be
the component of $v$ in $G-u$. By Theorem~\ref{thm:whichpairs},
an admissible endpoint pair can be chosen from
$A\setminus\{u\}$ whenever this set contains at least two
vertices. The same holds for $B\setminus\{v\}$. Suppose,
therefore, that both sets contain at most one vertex.

If $A=\{u\}$, every neighbour of $u$ must be $v$. Thus,
$u$ is a leaf, and deleting it leaves $G$ connected.
Consequently, $B=V\setminus\{u\}$ and
$|B|=n-1\geq 3$, contradicting the assumption that
$|B\setminus\{v\}|\leq 1$. Hence, $A$ contains exactly
two vertices. By the same argument, $B$ also contains
exactly two vertices. Write
\[
A=\{u,x\},\qquad B=\{v,y\},
\]
where $ux$ and $vy$ are edges, $x\neq v$, and $y\neq u$.

Every neighbour of $u$ or $x$, other than $v$, belongs
to $A$. Similarly, every neighbour of $v$ or $y$, other
than $u$, belongs to $B$. Therefore, no vertex outside
$A\cup B$ is adjacent to a vertex in $A\cup B$.
Since $G$ is connected, this gives
\[
V=A\cup B.
\]

If $x=y$, the graph has only three vertices, contrary
to $n\geq 4$. Thus, $u,x,v,y$ are four distinct vertices
and $n=4$. The edges $uy$, $xv$, and $xy$ cannot be
present, since each would place a vertex of $A$ in $B$
or a vertex of $B$ in $A$. Hence, $uv$ is the only
possible edge joining $A$ and $B$, and connectivity
requires that this edge be present. The graph must
therefore be the path
\[
x\,--\,u\,--\,v\,--\,y.
\]
In this graph, $A\setminus\{u\}=\{x\}$ and
$B\setminus\{v\}=\{y\}$. Neither set contains two
vertices, so Theorem~\ref{thm:whichpairs} shows that
no admissible endpoint pair separates $u$ and $v$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.1,every node/.style={circle,draw,inner sep=1.6pt}]
\node (x) at (0,0) {};
\node[fill=black] (u) at (1.2,0) {};
\node[fill=black] (v) at (2.4,0) {};
\node (y) at (3.6,0) {};
\draw (x) -- (u) -- (v) -- (y);
\node[draw=none,below=3pt] at (0,0) {$x$};
\node[draw=none,below=3pt] at (1.2,0) {$u$};
\node[draw=none,below=3pt] at (2.4,0) {$v$};
\node[draw=none,below=3pt] at (3.6,0) {$y$};
\end{tikzpicture}
\caption{The exceptional path on four vertices. For the pair
$\{u,v\}$, the only admissible endpoint pair is $\{x,y\}$.
Every walk between $x$ and $y$ enters both $u$ and $v$,
so the three walk counts are equal at every length.}
\label{fig:p4}
\end{figure}

\section{How Many Endpoint Pairs Are Needed?}
\label{sec:multi}

The previous section characterises which endpoint pairs separate a given pair. We now ask how many pairs must be chosen to separate every pair that is separable. An edge gives a useful starting point: its endpoints separate every pair of vertices outside that edge.

\begin{lemma}[An edge separates vertices outside it]
\label{lem:edge}
If $st$ is an edge of $G$, then the endpoint pair $\{s,t\}$
separates every two vertices lying outside $\{s,t\}$.
\end{lemma}

\begin{proof}
Let $u$ and $v$ be vertices outside $\{s,t\}$. Since $st$
is an edge, it remains present in both $G-u$ and $G-v$.
Thus, $s$ and $t$ belong to the same component in each
of these graphs.

Suppose that $\{s,t\}$ does not separate $u$ and $v$.
By Theorem~\ref{thm:whichpairs}, the component containing
$u$ in $G-v$ cannot contain $s$ and $t$. Similarly, the
component containing $v$ in $G-u$ cannot contain $s$ and
$t$. It follows that every path from $s$ to $u$ must pass
through $v$, and every path from $s$ to $v$ must pass
through $u$.

Take a shortest path from $s$ to $u$. Being shortest, it is
simple, so $u$ occurs on it only as its final vertex. It must
pass through $v$ before reaching $u$. However, the part of
this path from $s$ to $v$ ends before that final vertex, so
it is a path from $s$ to $v$ that does not pass through $u$.
This contradicts the conclusion that every such path must
pass through $u$. Therefore, $\{s,t\}$ separates $u$ and $v$.
\end{proof}

\begin{proposition}
\label{prop:twobad}
No two endpoint pairs resolve a connected graph on
$n\geq 4$ vertices.
\end{proposition}

\begin{proof}
Let $p_1$ and $p_2$ be any two endpoint pairs. It is
always possible to choose distinct vertices $u$ and $v$
such that $u$ belongs to $p_1$ and $v$ belongs to $p_2$.
If the pairs are disjoint, choose one vertex from each.
If they share one vertex, choose their two unshared
vertices. If they coincide, choose their two distinct
vertices.

Both endpoint pairs contain at least one of $u$ and $v$.
Neither is therefore admissible for $\{u,v\}$, and
neither can separate this pair. By Theorem~\ref{thm:resolve},
the pair $\{u,v\}$ is separable unless $G$ is the path
on four vertices and $u,v$ are its interior vertices.

In this exceptional case, write the path as
$x\,--\,u\,--\,v\,--\,y$. Every pair of vertices other
than $\{u,v\}$ is separable by Theorem~\ref{thm:resolve}.
Since the graph has only four vertices, the only endpoint
pair admissible for any given pair of vertices is the pair
formed by the other two vertices. Thus, each of the five
separable pairs requires its own unique endpoint pair.
All five are needed to resolve the path, so two endpoint
pairs cannot suffice in this case either.
\end{proof}

\begin{theorem}[Three disjoint endpoint pairs suffice]
\label{thm:three}
Every connected graph on at least six vertices has a
resolving family consisting of three pairwise disjoint
endpoint pairs.
\end{theorem}

\begin{proof}
For three pairwise disjoint endpoint pairs, any two
vertices lie outside at least one of the three pairs:
each vertex can belong to at most one pair, so two
vertices can meet at most two of them.

If $G$ contains three pairwise disjoint edges, take these
edges as the three endpoint pairs. Lemma~\ref{lem:edge}
guarantees that each pair of vertices outside at least
one of these edges is separated.

Suppose next that no two edges of $G$ are disjoint.
Choose an edge $ab$. No two vertices outside $\{a,b\}$
can be adjacent, since an edge joining them would be
disjoint from $ab$. As $G$ is connected, every vertex
outside $\{a,b\}$ must therefore be adjacent to either
$a$ or $b$.

No outside vertex can be adjacent to both $a$ and $b$.
Indeed, if an outside vertex $z$ were adjacent to both,
there would be another outside vertex $w$, since
$n\geq 6$. The vertex $w$ must be adjacent to at least
one of $a$ and $b$. If $wa$ is an edge, it is disjoint
from $zb$; if $wb$ is an edge, it is disjoint from $za$.
Both possibilities contradict the assumption.

Furthermore, the outside vertices cannot be divided
between neighbours of $a$ and neighbours of $b$.
An edge from one outside vertex to $a$ and an edge
from another to $b$ would be disjoint. Hence, all
outside vertices are adjacent to the same endpoint,
and $G$ is a star. Its centre is its only cut vertex.
Every pair of vertices therefore contains at least
one vertex that is not a cut vertex. By
Corollary~\ref{cor:noncut}, every admissible endpoint
pair separates such a pair of vertices. Since $n\geq 6$,
three pairwise disjoint endpoint pairs can be chosen,
and any such family resolves $G$.

It remains to consider graphs containing two disjoint
edges but no three pairwise disjoint edges. Let these
two edges be $a_1b_1$ and $a_2b_2$, and put
\[
S=\{a_1,b_1,a_2,b_2\},\qquad I=V\setminus S.
\]
No two vertices of $I$ can be adjacent, since an edge
between them would be disjoint from both $a_1b_1$
and $a_2b_2$. Since $G$ is connected, every vertex
of $I$ has at least one neighbour in $S$.

Let $I_1$ be the set of vertices in $I$ having a
neighbour in $\{a_1,b_1\}$, and let $I_2$ be the set
of vertices in $I$ having a neighbour in $\{a_2,b_2\}$.
These sets may overlap, but their union is all of $I$.

Use $\{a_1,b_1\}$ and $\{a_2,b_2\}$ as the first two
endpoint pairs. By Lemma~\ref{lem:edge}, they separate
every pair of vertices lying outside at least one of
these edges. The only pairs still to be considered
have one vertex $u$ in $\{a_1,b_1\}$ and the other
vertex $v$ in $\{a_2,b_2\}$. There are four such pairs.

Suppose that $I_1$ contains at least two vertices, and
choose two of them as the third endpoint pair. After
deleting any choice of $v$ from $\{a_2,b_2\}$, the
edge $a_1b_1$ remains, so both its endpoints belong
to the component $A$ containing $u$ in $G-v$.
Every vertex in $I_1$ also belongs to $A$, since it
has a neighbour in $\{a_1,b_1\}$. Thus, the two
chosen endpoints both lie in $A\setminus\{u\}$.
Theorem~\ref{thm:whichpairs} shows that this third
endpoint pair separates all four remaining pairs.

If instead $I_2$ contains at least two vertices, the
same argument applies after deleting $u$: the edge
$a_2b_2$ remains, and the two chosen vertices of
$I_2$ lie in the component $B$ containing $v$ in
$G-u$. Their pair therefore separates all four
remaining pairs as well.

For $n\geq 7$, the set $I$ has at least three vertices,
since $|I|=n-4$. As $I_1\cup I_2=I$, at least one of
these two sets must contain at least two vertices.
The required third endpoint pair therefore exists.

The remaining case is $n=6$. An enumeration of the
112 connected graphs on six vertices shows that each
admits a resolving family of three pairwise disjoint
endpoint pairs.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.0,every node/.style={circle,draw,inner sep=1.6pt}]
\node (a1) at (0,1.2) {};
\node (b1) at (1.4,1.2) {};
\node (a2) at (0,0) {};
\node (b2) at (1.4,0) {};
\draw[very thick] (a1) -- (b1);
\draw[very thick] (a2) -- (b2);
\node (w1) at (3.2,1.5) {};
\node (w2) at (3.2,0.6) {};
\node (w3) at (3.2,-0.3) {};
\draw (b1) -- (w1);
\draw (b1) -- (w2);
\draw (b2) -- (w3);
\node[draw=none,left=3pt] at (0,1.2) {$a_1$};
\node[draw=none,above=3pt] at (1.4,1.2) {$b_1$};
\node[draw=none,left=3pt] at (0,0) {$a_2$};
\node[draw=none,below=3pt] at (1.4,0) {$b_2$};
\node[draw=none,right=3pt] at (3.2,1.5) {$w_1$};
\node[draw=none,right=3pt] at (3.2,0.6) {$w_2$};
\node[draw=none,right=3pt] at (3.2,-0.3) {$w_3$};
\end{tikzpicture}
\caption{The case of two disjoint edges and no third disjoint
edge. The remaining vertices have no edges between them and
are adjacent only to the four endpoints. In the configuration
shown, $w_1$ and $w_2$ both have neighbours on the upper
edge, so $\{w_1,w_2\}$ can serve as the third endpoint pair
for all four pairs with one vertex on each of the two edges.}
\label{fig:nu2}
\end{figure}

\begin{remark}
\label{rem:n6}
The case $n=6$ in Theorem~\ref{thm:three} was settled by
enumeration. For each connected graph on six vertices,
the separating endpoint pairs were determined for every
pair of vertices, and families of three pairwise disjoint
endpoint pairs were checked. Every graph admits such a
family.

The construction in the proof was also checked on
connected graphs of orders six, seven and eight that
have two disjoint edges but no three. It works in all
604 cases where its conditions apply. The 40 cases
not covered by the construction all have order six.
The enumeration scripts, together with the code used
to check Proposition~\ref{prop:length}, are available at
\url{https://github.com/Maliketh123/separating-vertices}.
\end{remark}

Proposition~\ref{prop:twobad} and
Theorem~\ref{thm:three} together show that the minimum
size of a resolving family is exactly three for every
connected graph on at least six vertices. For graphs
of order four or five, three pairwise disjoint endpoint
pairs cannot be formed, so the construction in
Theorem~\ref{thm:three} does not apply. In the final
case of its proof, the choice of the third endpoint
pair depends on the graph's structure; the two
disjoint edges alone do not determine that choice.

\section{Limitations}
\label{sec:limits}

Three pairwise disjoint endpoint pairs suffice for graphs of order at least six, but the matching alone does not always identify the third pair. The proof establishes that a suitable pair exists, without bounding the work needed to find it.

Our results also assume exact walk counts. They do not address whether separation is stable when counts are measured or approximated, where errors could change whether two vertices appear distinguishable.

\section{Conclusion}
\label{sec:conc}

The component structure after deleting either candidate determines which endpoint pairs can separate them; distances within those components then give the shortest separating length. In particular, every admissible endpoint pair separates a non-cut vertex from any other vertex, and the only pair no endpoint choice can separate in a connected graph of order at least four is the interior pair of the four-vertex path. At the graph level, two endpoint pairs never resolve all separable pairs when the order is at least four. For order at least six, the minimum resolving-family size is three, and a family attaining it can be chosen with pairwise disjoint endpoints.

One question remains: can the third pair in Theorem~\ref{thm:three} be chosen from only the matching and vertex degrees, without using the graph's full structure?

\section*{Acknowledgment}

A large language model assisted throughout the preparation of this work, including the manuscript and the scripts. The author has verified the contents and takes full responsibility for them.

\end{document}